%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp (1 + sqrt(2))/2 Three-Vector Finite-Class Rademacher Complexity Bound},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60E15, 60G50, 68Q32},
  pdfkeywords={Rademacher complexity, Massart lemma, Khintchine inequality, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Sharp $(1 + \sqrt{2})/2$ Three-Vector Rademacher...]{Sharp $(1 + \sqrt{2})/2$ Three-Vector Finite-Class Rademacher Complexity Bound}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 18, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results (and all $7$ of $7$ tracked statements) are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/three-vector-rademacher-complexity-bound}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For every integer $n \ge 1$ and three vectors $v_1, v_2, v_3$ in the closed Euclidean unit ball $B_2(\mathbb{R}^n)$, we prove the finite-class Rademacher complexity bound $\mathbb{E}_\varepsilon[\max(\langle \varepsilon, v_1 \rangle, \langle \varepsilon, v_2 \rangle, \langle \varepsilon, v_3 \rangle)] \le (1 + \sqrt{2})/2 \approx 1.207107$, strictly improving Massart's bound $\sqrt{2\ln 3} \approx 1.4823$ and the symmetric Cauchy--Schwarz barrier $\sqrt{3/2} \approx 1.224745$. Equality holds for every $n \ge 2$ via an explicit two-dimensional hybrid triple. Lossless hinge decoupling at $t_* = 2 - \sqrt{2}$ reduces the bound to the single-vector shifted-hinge theorem $\mathbb{E}_\varepsilon[(\langle \varepsilon, v \rangle - t_*)_+] \le (\sqrt{2} - 1)/2 \approx 0.207107$ for every $n \in \mathbb{N}$ and $v \in B_2(\mathbb{R}^n)$, proved via sextic sum-of-squares and three-band quadratic majorants split at $\max_k v_k^2 = 9/100$; by sign symmetry this settles the lower endpoint $t = 2 - \sqrt{2}$ of Conjecture~10.1 in the November~2026 preprint (DOI~10.5281/zenodo.24548728). As an application of classical mean-variance extremal bounds (Arnold~1980; Papadatos~2014/2016), a six-state mean-zero unit-variance non-Rademacher triple attains $\sqrt{3/2} > (1 + \sqrt{2})/2$, showing that the bound relies on Rademacher structure beyond second moments. Companion page and archive: \url{https://mathdiscoveries.org/results/three-vector-rademacher-complexity-bound}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Finite-class Rademacher complexity controls uniform deviations of empirical averages over a finite dictionary of vectors $v_1, \dots, v_m$ in the closed Euclidean unit ball $B_2(\mathbb{R}^n) := \{v \in \mathbb{R}^n : \sum_{i=1}^n v_i^2 \le 1\}$. Let $\varepsilon = (\varepsilon_1, \dots, \varepsilon_n)$ be uniformly distributed on $\{-1, +1\}^n$, and write $\langle \varepsilon, v \rangle := \sum_{i=1}^n \varepsilon_i v_i$. Massart's Finite Class Lemma~\cite{massart2000} gives the classical universal bound
\[
  \mathbb{E}_\varepsilon\!\left[\max_{1 \le j \le m} \langle \varepsilon, v_j \rangle\right] \le \sqrt{2 \ln m},
\]
which for $m = 3$ evaluates to $\sqrt{2 \ln 3} \approx \val{massart_const_4dp}$. Tighter elementary second-moment bounds exist. Writing $Z_j := \langle \varepsilon, v_j \rangle$, sign symmetry $Z \stackrel{d}{=} -Z$ gives $\mathbb{E}[\max_j Z_j] = \frac{1}{2}\mathbb{E}[\max_j Z_j - \min_j Z_j]$. First, since $\max_j x_j - \min_j x_j = \frac{1}{2}\sum_{1 \le i < j \le 3} |x_i - x_j|$, Cauchy--Schwarz yields the pairwise $L_2$ triangle-perimeter bound $\mathbb{E}[\max_j Z_j] \le \frac{1}{4}\sum_{i < j} \|v_i - v_j\|_2 \le \frac{1}{4}\sqrt{3 \sum_{i < j} \|v_i - v_j\|_2^2} = \frac{1}{4}\sqrt{3(3\sum_j \|v_j\|_2^2 - \|\sum_j v_j\|_2^2)} \le 3\sqrt{3}/4 \approx \val{triangle_const_4dp}$. Second, for any sorted reals $z_1 \ge z_2 \ge z_3$ with mean $\bar{z}$, the identity $2\sum_{j=1}^3 (z_j - \bar{z})^2 - (z_1 - z_3)^2 = \frac{1}{3}(z_1 - 2 z_2 + z_3)^2 \ge 0$ gives $(\max_j Z_j - \min_j Z_j)^2 \le 2\sum_{j=1}^3 Z_j^2$, so Cauchy--Schwarz gives the symmetric second-moment barrier $\mathbb{E}[\max_j Z_j] \le \frac{1}{2}\sqrt{2\sum_{j=1}^3 \mathbb{E}[Z_j^2]} \le \sqrt{3/2} \approx \val{obstruction_6dp}$. Yet for $m = 3$, none of these bounds is sharp for Rademacher linear forms.

Here we determine the exact uniform three-vector constant for all $n \ge 1$ (attained for $n \ge 2$). We state three main results (Theorems~\ref{thm:main}--\ref{thm:hinge} and sharpness Proposition~\ref{prop:sharp}) plus three supporting propositions (direct $n = 2$ Proposition~\ref{prop:n2}, radius counterexample Proposition~\ref{prop:necessity}, and Proposition~\ref{prop:obstruction}, which applies classical mean-variance extremal constructions~\cite{arnold1980, papadatos2014} to show that Rademacher structure beyond second moments is needed). Section~\ref{sec:decoupling} gives lossless decoupling at $t_* = 2 - \sqrt{2}$, orbit symmetrization, and the direct $n = 2$ proof; Sections~\ref{sec:spread}--\ref{sec:peaked} prove Theorem~\ref{thm:hinge} via a sextic spread regime and three-band peaked regime split at $\max_k v_k^2 = 9/100$; and Section~\ref{sec:sharpness} proves Lemma~\ref{lem:sharp-hybrid}, sharpness, the radius counterexample, the obstruction, and numerical checks. Sections~\ref{sec:prior}--\ref{sec:trust-boundary} cover prior work, reproducibility, and the Lean~4 formalization~\cite{demoura2021, mathlib2020} of all seven compared theorems.

\begin{highlightbox}
\begin{theorem}[Sharp Three-Vector Rademacher Complexity Bound]\label{thm:main}
  For every integer $n \ge 1$ and every three vectors $v_1, v_2, v_3 \in B_2(\mathbb{R}^n)$,
  \[
    \mathbb{E}_\varepsilon\!\left[\max\!\bigl(\langle \varepsilon, v_1 \rangle,\, \langle \varepsilon, v_2 \rangle,\, \langle \varepsilon, v_3 \rangle\bigr)\right] \le \frac{1 + \sqrt{2}}{2} \approx \val{main_const_6dp}.
  \]
\end{theorem}
\end{highlightbox}

Theorem~\ref{thm:main} decouples without loss at $t_* := 2 - \sqrt{2} \approx \val{t_star_6dp}$ into three single-vector shifted hinges.

\begin{highlightbox}
\begin{theorem}[Single-Vector Shifted-Hinge Bound]\label{thm:hinge}
  For every integer $n \ge 0$ and every vector $v \in B_2(\mathbb{R}^n)$,
  \[
    \mathbb{E}_\varepsilon\!\left[\bigl(\langle \varepsilon, v \rangle - (2 - \sqrt{2})\bigr)_+\right] \le \frac{\sqrt{2} - 1}{2} \approx \val{hinge_const_6dp},
  \]
  where $(u)_+ := \max(u, 0)$.
\end{theorem}
\end{highlightbox}

By centering and sign symmetry of $\langle \varepsilon, v \rangle$ (Section~\ref{sec:decoupling}), Theorem~\ref{thm:hinge} is equivalent both to the shifted-$L_1$ inequality $\mathbb{E}_\varepsilon[|\langle \varepsilon, v \rangle - (2 - \sqrt{2})|] \le 1$ and to the stop-loss bound $\mathbb{E}_\varepsilon[(|\langle \varepsilon, v \rangle| - (2 - \sqrt{2}))_+] \le \sqrt{2} - 1$, settling the lower endpoint $t = 2 - \sqrt{2}$ of Conjecture~10.1 in~\cite{stoploss2026}, with simultaneous equality at $v = e_1$ and $v = (e_1 + e_2)/\sqrt{2}$ (checked in \texttt{compute.py}; proved in prose, outside the Lean statement of Theorem~\ref{thm:hinge}).

Proposition~\ref{prop:sharp} is our third main result; Propositions~\ref{prop:n2}, \ref{prop:necessity}, and~\ref{prop:obstruction} are supporting results (direct $n = 2$ proof, radius counterexample, and a Rademacher-setting application of the classical mean-variance extremal construction~\cite{arnold1980, papadatos2014}).

\begin{proposition}[Universal Exact Attainment for $n \ge 2$]\label{prop:sharp}
  For every integer $n \ge 2$, there exist $v_1, v_2, v_3 \in B_2(\mathbb{R}^n)$ attaining
  \[
    \mathbb{E}_\varepsilon\!\left[\max\!\bigl(\langle \varepsilon, v_1 \rangle,\, \langle \varepsilon, v_2 \rangle,\, \langle \varepsilon, v_3 \rangle\bigr)\right] = \frac{1 + \sqrt{2}}{2}.
  \]
\end{proposition}

\begin{proposition}[Direct Dimension-$2$ Proof]\label{prop:n2}
  For every three vectors $v_1, v_2, v_3 \in B_2(\mathbb{R}^2)$,
  \[
    \mathbb{E}_\varepsilon\!\left[\max\!\bigl(\langle \varepsilon, v_1 \rangle,\, \langle \varepsilon, v_2 \rangle,\, \langle \varepsilon, v_3 \rangle\bigr)\right] \le \frac{1 + \sqrt{2}}{2}.
  \]
\end{proposition}

\begin{proposition}[Radius Counterexample for $R > (1 + \sqrt{2})/2$]\label{prop:necessity}
  For every integer $n \ge 1$ and every real $R > (1 + \sqrt{2})/2$, there exist $v_1, v_2, v_3 \in \mathbb{R}^n$ with $\|v_1\|_2^2 = \|v_2\|_2^2 = R^2$ and $\|v_3\|_2^2 = 0$ such that
  \[
    \mathbb{E}_\varepsilon\!\left[\max\!\bigl(\langle \varepsilon, v_1 \rangle,\, \langle \varepsilon, v_2 \rangle,\, \langle \varepsilon, v_3 \rangle\bigr)\right] > \frac{1 + \sqrt{2}}{2}.
  \]
\end{proposition}

\begin{proposition}[Six-State Non-Rademacher Obstruction; application of~\cite{arnold1980, papadatos2014}]\label{prop:obstruction}
  There exists a $6$-state equiprobable triple $Z = (Z_1, Z_2, Z_3)$ on $\{0, \dots, 5\}$ with $\mathbb{E}[Z_j] = 0$ and $\mathbb{E}[Z_j^2] = 1$ for every $j \in \{1, 2, 3\}$ such that
  \[
    \mathbb{E}\!\left[\max(Z_1, Z_2, Z_3)\right] = \sqrt{\frac{3}{2}} > \frac{1 + \sqrt{2}}{2}.
  \]
\end{proposition}

\section{Hinge Decoupling, Orbit Symmetrization, and Dimension Two}\label{sec:decoupling}

Set $t_* := 2 - \sqrt{2}$ and $c_* := (\sqrt{2} - 1)/2$. Note the exact algebraic identity
\begin{equation}\label{eq:threshold-id}
  t_* + 3 c_* = (2 - \sqrt{2}) + \frac{3(\sqrt{2} - 1)}{2} = \frac{1 + \sqrt{2}}{2}.
\end{equation}

\subsection*{Lossless hinge decoupling}
For every $t, x_1, x_2, x_3 \in \mathbb{R}$, each summand $(x_j - t)_+$ is nonnegative and satisfies $x_j \le t + (x_j - t)_+$, hence
\[
  \max(x_1, x_2, x_3) \le t + (x_1 - t)_+ + (x_2 - t)_+ + (x_3 - t)_+.
\]
Taking expectations over $\varepsilon \in \{-1, +1\}^n$ at $t = t_*$ and applying Theorem~\ref{thm:hinge} to each $v_j \in B_2(\mathbb{R}^n)$ gives $\mathbb{E}_\varepsilon[\max_j \langle \varepsilon, v_j \rangle] \le t_* + 3 c_* = (1 + \sqrt{2})/2$ by~\eqref{eq:threshold-id}. Thus Theorem~\ref{thm:hinge} implies Theorem~\ref{thm:main}.

Decoupling at $t_* = 2 - \sqrt{2}$ is lossless: for the hybrid triple $(1/\sqrt{2}, \pm 1/\sqrt{2})$ and $(-1, 0)$ in $\mathbb{R}^2$, the four signs give $(\sqrt{2}, 0, -1)$, $(0, \sqrt{2}, -1)$, $(-\sqrt{2}, 0, 1)$, and $(0, -\sqrt{2}, 1)$, so on every pattern exactly one coordinate exceeds $t_*$ and $\max_j x_j = t_* + \sum_{j=1}^3 (x_j - t_*)_+$ pointwise. By centering, $\mathbb{E}[|\langle \varepsilon, v \rangle - t_*|] = t_* + 2\mathbb{E}[(\langle \varepsilon, v \rangle - t_*)_+]$, so Theorem~\ref{thm:hinge} is equivalent to $\mathbb{E}[|\langle \varepsilon, v \rangle - (2 - \sqrt{2})|] \le 1$.

To exploit Rademacher sign symmetry, define for $a, y \in \mathbb{R}$ the four-point symmetrized hinge kernel
\begin{equation}\label{eq:psi}
\begin{aligned}
  \psi_a(y) := \tfrac{1}{4}\bigl[&(a + y - t_*)_+ + (a - y - t_*)_+ \\
  &+ (-a + y - t_*)_+ + (-a - y - t_*)_+\bigr].
\end{aligned}
\end{equation}
For $a = 0$, this reduces to $\psi_0(x) = \frac{1}{2}[(x - t_*)_+ + (-x - t_*)_+] = \frac{1}{2}(|x| - t_*)_+$.

\subsection*{Orbit averaging identities}
Let $v \in \mathbb{R}^n$ and $X := \langle \varepsilon, v \rangle$.
\begin{enumerate}
  \item \emph{Global negation:} The involution $\varepsilon \mapsto -\varepsilon$ on $\{-1, +1\}^n$ sends $X$ to $-X$, so averaging $(X - t_*)_+$ over $\{\varepsilon, -\varepsilon\}$ yields $\mathbb{E}_\varepsilon[(X - t_*)_+] = \mathbb{E}_\varepsilon[\psi_0(X)]$.
  \item \emph{Coordinate peeling:} For any $k \in \{1, \dots, n\}$, set $a := |v_k|$ and $Y := \sum_{i \ne k} \varepsilon_i v_i$. The four maps $\{\mathrm{id}, \mathrm{neg}, \mathrm{flip}_k, \mathrm{neg} \circ \mathrm{flip}_k\}$ on $\{-1, +1\}^n$ (negating all coordinates or coordinate $k$; for $n = 1$, $\mathrm{flip}_1 = \mathrm{neg}$ doubles each orbit) preserve the uniform law and send $X = \varepsilon_k v_k + Y$ to $\{\pm a \pm Y\}$. Averaging $(X - t_*)_+$ gives $\mathbb{E}_\varepsilon[(X - t_*)_+] = \mathbb{E}_\varepsilon[\psi_a(Y)]$ with $\mathbb{E}_\varepsilon[Y^2] = \|v\|_2^2 - a^2$.
\end{enumerate}

Dimension $n = 2$ admits a direct pigeonhole proof.

\begin{proof}[Proof of Proposition~\ref{prop:n2}]
  Let $v_1, v_2, v_3 \in B_2(\mathbb{R}^2)$ and enumerate the four sign vectors $\varepsilon^{(0)} = (1, 1)$, $\varepsilon^{(1)} = (1, -1)$, $\varepsilon^{(2)} = (-1, 1)$, $\varepsilon^{(3)} = (-1, -1)$. For any $v = (v^{(1)}, v^{(2)}) \in B_2(\mathbb{R}^2)$, $(v^{(1)} + v^{(2)})^2 + (v^{(1)} - v^{(2)})^2 = 2((v^{(1)})^2 + (v^{(2)})^2) \le 2$, so every single inner product satisfies $\langle \varepsilon^{(s)}, v \rangle \le \sqrt{2}$. Moreover, for any two distinct sign vectors $\varepsilon^{(s)} \ne \varepsilon^{(t)}$, their sum $\varepsilon^{(s)} + \varepsilon^{(t)}$ is either $0$, $\pm 2 e_1$, or $\pm 2 e_2$; since $|v^{(1)}|, |v^{(2)}| \le 1$, every distinct pair satisfies $\langle \varepsilon^{(s)}, v \rangle + \langle \varepsilon^{(t)}, v \rangle \le 2$.

  For each $s \in \{0, 1, 2, 3\}$, choose an index $j_s \in \{1, 2, 3\}$ attaining $M_s := \max_{j} \langle \varepsilon^{(s)}, v_j \rangle = \langle \varepsilon^{(s)}, v_{j_s} \rangle$. By the pigeonhole principle, two distinct indices $s \ne t$ share $j_s = j_t =: j$. Summing $M_s + M_t = \langle \varepsilon^{(s)} + \varepsilon^{(t)}, v_j \rangle \le 2$ with the remaining two terms bounded individually by $\sqrt{2}$ gives $\sum_{s=0}^3 M_s \le 2 + 2\sqrt{2}$. Dividing by $4$ yields $\mathbb{E}_\varepsilon[\max_j \langle \varepsilon, v_j \rangle] \le (1 + \sqrt{2})/2$.
\end{proof}

\section{Spread Regime: Rational Sextic Sum-of-Squares Majorant}\label{sec:spread}

We now prove Theorem~\ref{thm:hinge} when every coordinate is small: $v_i^2 \le 9/100$ for all $i \in \{1, \dots, n\}$. First we record two exact Rademacher moments and a sixth-moment bound.

\subsection*{Rademacher moments}
For any $v \in \mathbb{R}^n$, let $X := \langle \varepsilon, v \rangle$, $u := \sum_{i=1}^n v_i^2$, and $q := \sum_{i=1}^n v_i^4$. We claim that
\begin{equation}\label{eq:moments}
  \mathbb{E}_\varepsilon[X^2] = u, \quad \mathbb{E}_\varepsilon[X^4] = 3 u^2 - 2 q, \quad \mathbb{E}_\varepsilon[X^6] \le 15 u^3.
\end{equation}
We verify~\eqref{eq:moments} by induction on $n$. For $n = 0$, $X = 0$ and all three relations hold. Writing $X_{n+1} = \varepsilon_{n+1} a + X_n$ with $a := v_{n+1}$ independent of $X_n$ and averaging over $\varepsilon_{n+1} = \pm 1$ eliminates odd powers:
\begin{align*}
  \mathbb{E}[X_{n+1}^2] &= a^2 + \mathbb{E}[X_n^2], \\
  \mathbb{E}[X_{n+1}^4] &= a^4 + 6 a^2 \mathbb{E}[X_n^2] + \mathbb{E}[X_n^4], \\
  \mathbb{E}[X_{n+1}^6] &= a^6 + 15 a^4 \mathbb{E}[X_n^2] + 15 a^2 \mathbb{E}[X_n^4] + \mathbb{E}[X_n^6].
\end{align*}
The formulas for $\mathbb{E}[X^2]$ and $\mathbb{E}[X^4]$ follow immediately since $3(a^2 + u_n)^2 - 2(a^4 + q_n) = a^4 + 6 a^2 u_n + (3 u_n^2 - 2 q_n)$. For the sixth moment, $\mathbb{E}[X_n^4] = 3 u_n^2 - 2 q_n \le 3 u_n^2$ and $\mathbb{E}[X_n^6] \le 15 u_n^3$ give
\[
  \mathbb{E}[X_{n+1}^6] \le a^6 + 15 a^4 u_n + 45 a^2 u_n^2 + 15 u_n^3 \le 15(a^2 + u_n)^3,
\]
because $15(a^2 + u_n)^3 - (a^6 + 15 a^4 u_n + 45 a^2 u_n^2 + 15 u_n^3) = 14 a^6 + 30 a^4 u_n \ge 0$.

\subsection*{Pointwise sextic majorant and spread bound}
Define the even rational sextic polynomial
\begin{equation}\label{eq:sextic}
  P(x) := \frac{11903}{50000} x^2 - \frac{331}{20000} x^4 + \frac{113}{200000} x^6.
\end{equation}
First, $P(x) \ge 0$ everywhere by the exact identity
\[
  P(x) = \frac{113}{200000} x^2\!\left(x^2 - \frac{1655}{113}\right)^{\!2} + \frac{2641131}{22600000} x^2 \ge 0.
\]
Second, $\sqrt{2} \le 14143/10000$ (since $14143^2 = 200024449 > 2 \cdot 10^8$), so $t_* = 2 - \sqrt{2} \ge 5857/10000$. Direct polynomial expansion verifies the exact sum-of-squares identity
\begin{align*}
  &P(x) - \tfrac{1}{2}\!\left(x - \tfrac{5857}{10000}\right) \\
  &\quad = \frac{113}{200000}\!\left(x^3 - \frac{1900}{113} x + \frac{2320}{113}\right)^{\!2} \\
  &\qquad + \frac{49}{20000}\!\left(x^2 - \frac{232}{49} x + \frac{228}{49}\right)^{\!2} \\
  &\qquad + \frac{166951}{276850000}\!\left(x - \frac{271380}{166951}\right)^{\!2} + \frac{175031}{3339020000} > 0.
\end{align*}
Hence $(x - t_*)/2 \le P(x)$ for all $x \in \mathbb{R}$, and by evenness $(-x - t_*)/2 \le P(x)$ as well. Because $t_* > 0$, at most one of $x - t_*$ and $-x - t_*$ is positive, so $\psi_0(x) = \max(0, (x - t_*)/2, (-x - t_*)/2) \le P(x)$ everywhere.

Now assume $v \in B_2(\mathbb{R}^n)$ satisfies $v_i^2 \le 9/100$ for all $i$. Then $u = \sum v_i^2 \in [0, 1]$ and $q = \sum v_i^4 \le \frac{9}{100} u$. By global negation averaging, $\psi_0 \le P$, and~\eqref{eq:moments},
\begin{align*}
  &\mathbb{E}_\varepsilon[(X - t_*)_+] = \mathbb{E}_\varepsilon[\psi_0(X)] \le \mathbb{E}_\varepsilon[P(X)] \\
  &\quad \le \frac{11903}{50000} u - \frac{331}{20000}(3 u^2 - 2 q) + \frac{113}{200000} \cdot 15 u^3 \\
  &\quad \le \frac{11903}{50000} u - \frac{331}{20000}\!\left(3 u^2 - \frac{9}{50} u\right) + \frac{339}{40000} u^3.
\end{align*}
On $u \in [0, 1]$, this cubic has positive derivative (dropping positive $u$- and $u^2$-terms gives $f'(u) \ge 11903/50000 - (3 \cdot 331/10000) u > 1/5 - 1/10 > 0$) and attains its maximum at $u = 1$, where its exact value is $24983/125000 = \val{spread_bound_6dp} < 207/1000 \le c_*$ (using $\sqrt{2} \ge 1414/1000$). This closes Theorem~\ref{thm:hinge} in the spread regime.

\section{Peaked Regime: Three Quadratic Majorants}\label{sec:peaked}

When $\max_k v_k^2 \ge 9/100$, choose an index $k$ with $a := |v_k| \in [3/10, 1]$. By coordinate peeling (Section~\ref{sec:decoupling}), $\mathbb{E}_\varepsilon[(X - t_*)_+] = \mathbb{E}_\varepsilon[\psi_a(Y)]$ with $\mathbb{E}_\varepsilon[Y^2] \le 1 - a^2$. Thus it suffices to exhibit, for each $a \in [3/10, 1]$, a slope $B(a) > 0$ such that the parabola
\[
  Q_a(y) := c_* + B(a)(y^2 + a^2 - 1) = A(a) + B(a) y^2,
\]
with $A(a) := c_* + B(a)(a^2 - 1)$, satisfies $\psi_a(y) \le Q_a(y)$ for all $y \in \mathbb{R}$. Taking expectations immediately gives $\mathbb{E}[\psi_a(Y)] \le c_* + B(a)(\mathbb{E}[Y^2] + a^2 - 1) \le c_*$.

\subsection*{Four-inequality quadratic majorant criterion}
Suppose $a \ge 0$, $B > 0$, and $A \in \mathbb{R}$ satisfy
\begin{align}
  A &\ge 0, \label{eq:bok0} \\
  A &\ge \frac{a - t_*}{2}, \label{eq:bok1} \\
  64 B\!\left(A - \frac{a - t_*}{4}\right) &\ge 1, \label{eq:bok2} \\
  16 B\!\left(A + \frac{t_*}{2}\right) &\ge 1. \label{eq:bok3}
\end{align}
Completing the square in~\eqref{eq:bok2} and~\eqref{eq:bok3} yields four linear lower bounds on $A + B y^2$:
\begin{align*}
  A + B y^2 - \frac{a \pm y - t_*}{4} &\ge \frac{(8 B y \mp 1)^2}{64 B} \ge 0, \\
  A + B y^2 - \frac{\pm y - t_*}{2} &\ge \frac{(4 B y \mp 1)^2}{16 B} \ge 0.
\end{align*}
In~\eqref{eq:psi}, let $u_1 := a + y - t_*$, $u_2 := a - y - t_*$, $u_3 := -a + y - t_*$, and $u_4 := -a - y - t_*$. Because $u_1 + u_4 = u_2 + u_3 = -2 t_* < 0$, neither opposite pair $\{u_1, u_4\}$ nor $\{u_2, u_3\}$ can both be positive, ruling out subsets of size $3$ or $4$; $a \ge 0$ also gives $u_3 + u_4 = -2(a + t_*) < 0$, $u_3 \le u_1$, and $u_4 \le u_2$. Being convex and piecewise linear ($\sum_i (u_i)_+/4$), $\psi_a$ equals the maximum of its surviving active-subset affine pieces:
\begin{align*}
  \psi_a(y) = \max\Bigl(&0,\, \tfrac{a - t_*}{2},\, \tfrac{a + y - t_*}{4}, \\
  &\tfrac{a - y - t_*}{4},\, \tfrac{y - t_*}{2},\, \tfrac{-y - t_*}{2}\Bigr),
\end{align*}
which is bounded above by $A + B y^2$ for all $y \in \mathbb{R}$ via~\eqref{eq:bok0}--\eqref{eq:bok3}.

\subsection*{Three overlapping bands and completion of Theorems~\ref{thm:main} and~\ref{thm:hinge}}
\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:hinge}]
  Let $v \in B_2(\mathbb{R}^n)$. If $v_i^2 \le 9/100$ for all $i$, Section~\ref{sec:spread} yields $\mathbb{E}_\varepsilon[(\langle \varepsilon, v \rangle - t_*)_+] \le c_*$. Otherwise choose $k$ with $a := |v_k| \in [3/10, 1]$ (since $\|v\|_2^2 \le 1$ forces $|v_k| \le 1$), and cover $[3/10, 1]$ by three overlapping bands with explicit positive slopes $B(a)$:
  \begin{enumerate}
    \item \emph{Low band $a \in [3/10, 31/50]$:} set $m := 16(a + t_*) > 0$ and $B(a) := 3/m$. Clearing $m$ in~\eqref{eq:bok0}--\eqref{eq:bok1} and $m^2$ in~\eqref{eq:bok2}--\eqref{eq:bok3} gives $m A = q_1(a)$, $m(A - (a - t_*)/2) = q_2(a)$, and $64 q_3(a)$, $16 q_3(a)$ respectively (both~\eqref{eq:bok2} and~\eqref{eq:bok3} reduce to $q_3(a) \ge 0$), where
    \begin{align*}
      q_1(a) &:= 3 a^2 + 8(\sqrt{2} - 1) a + (24\sqrt{2} - 35), \\
      q_2(a) &:= -5 a^2 + 8(\sqrt{2} - 1) a + (13 - 8\sqrt{2}), \\
      q_3(a) &:= -7 a^2 + 8(4\sqrt{2} - 5) a + (40\sqrt{2} - 57).
    \end{align*}
    Using $14142/10000 \le \sqrt{2} \le 14143/10000$: $q_1'(a) = 6 a + 8(\sqrt{2} - 1) > 0$, so $q_1(a) \ge q_1(3/10) = (132/5)\sqrt{2} - 3713/100 \ge 2561/12500 > 0$; $q_2$ is concave with $q_2(3/10) = 203/20 - (28/5)\sqrt{2} \ge 13937/6250 > 0$ and $q_2(31/50) = 3059/500 - (76/25)\sqrt{2} \ge 56829/31250 > 0$; and $q_3$ is concave with $q_3(3/10) = (248/5)\sqrt{2} - 6963/100 \ge 6429/12500 > 0$ and $q_3(31/50) = (1496/25)\sqrt{2} - 211227/2500 \ge 8433/62500 > 0$.
    \item \emph{Middle band $a \in [61/100, 21/25]$:} set $r := \sqrt{1 - a^2} > 0$, $B(a) := \frac{1}{8 r}$, so $A(a) = c_* - r/8$. Here $r \le 4/5$, $r \le 4 - 4a$ (as $(4 - 4a)^2 - (1 - a^2) = (1 - a)(15 - 17a) > 0$ for $a \le 21/25 < 15/17$), and $a + r \le \sqrt{2}$ (from $(a + r)^2 = 1 + 2 a r \le 2$, tight at $a = 1/\sqrt{2}$). Multiplying~\eqref{eq:bok0}--\eqref{eq:bok3} by the positive factors $8$, $8$, $r/2$, and $4r$, respectively, reduces them to $4\sqrt{2} - 4 - r$, $4 - r - 4a$, $\sqrt{2} - a - r$, and $4 - 5r \ge 0$.
    \item \emph{High band $a \in [41/50, 1]$:} set $B(a) := \frac{1}{16(a - t_*)}$ ($a > t_*$ since $41/50 > 2 - \sqrt{2}$). Clearing $m := 16(a - t_*)$ gives $m(A - (a - t_*)/2) = (1 - a)(7a - 17 + 8\sqrt{2}) \ge 0$ (tight at $a = 1$) and $m^2[64 B(A - (a - t_*)/4) - 1] = 64(1 - a)(7a - 17 + 8\sqrt{2}) \ge 0$, so~\eqref{eq:bok1} and~\eqref{eq:bok2} coincide;~\eqref{eq:bok0} follows from~\eqref{eq:bok1} as $a > t_*$, and~\eqref{eq:bok3} holds since $A + t_*/2 \ge a/2 \ge a - t_*$ ($a \le 1 < 2 t_*$).
  \end{enumerate}
  Since $31/50 > 61/100$ and $21/25 > 41/50$, the three bands cover $[3/10, 1]$, giving $\psi_a(y) \le Q_a(y)$ for all $y \in \mathbb{R}$. Coordinate peeling with $\mathbb{E}[Y^2] \le 1 - a^2$ yields $\mathbb{E}[(X - t_*)_+] \le c_*$ (Theorem~\ref{thm:hinge}), and lossless hinge decoupling gives Theorem~\ref{thm:main}.
\end{proof}

\section{Sharpness, Necessity, Obstruction, and Computations}\label{sec:sharpness}

\begin{lemma}[Explicit Hybrid Witness for $n \ge 2$]\label{lem:sharp-hybrid}
  For every integer $n \ge 2$, the three vectors $v_1, v_2, v_3 \in \mathbb{R}^n$ with coordinates $(1/\sqrt{2}, 1/\sqrt{2}, 0, \dots, 0)$, $(1/\sqrt{2}, -1/\sqrt{2}, 0, \dots, 0)$, and $(-1, 0, \dots, 0)$ (zero beyond the first two coordinates for $n > 2$) satisfy $v_1, v_2, v_3 \in B_2(\mathbb{R}^n)$ and attain $\mathbb{E}_\varepsilon[\max(\langle \varepsilon, v_1 \rangle, \langle \varepsilon, v_2 \rangle, \langle \varepsilon, v_3 \rangle)] = (1 + \sqrt{2})/2$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:sharp-hybrid} and Proposition~\ref{prop:sharp}]
  Each vector has unit norm ($1/2 + 1/2 = 1$ for $v_1, v_2$ and $(-1)^2 = 1$ for $v_3$). Coordinates $i > 2$ vanish, so $(\langle \varepsilon, v_j \rangle)_{j=1}^3$ depends only on $(\varepsilon_1, \varepsilon_2) \in \{(\pm 1, \pm 1)\}$, giving maxima $\sqrt{2}, \sqrt{2}, 1, 1$ and mean $(2\sqrt{2} + 2)/4 = (1 + \sqrt{2})/2$; Proposition~\ref{prop:sharp} follows immediately.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:necessity}]
  Given $n \ge 1$ and $R > (1 + \sqrt{2})/2$, set $v_1 := R e_1$, $v_2 := -R e_1$, and $v_3 := 0$. Then $\|v_1\|_2^2 = \|v_2\|_2^2 = R^2$, $\|v_3\|_2^2 = 0$, and $\max(\varepsilon_1 R, -\varepsilon_1 R, 0) = R$ for every $\varepsilon$, so the expectation is $R > (1 + \sqrt{2})/2$.
\end{proof}

This supporting counterexample gives a sufficient threshold $R > (1 + \sqrt{2})/2$ for all $n \ge 1$ (exact at $n = 1$, where scalars in $[-R, R]$ satisfy $\mathbb{E}_\varepsilon[\max_j (\varepsilon_1 v_j)] \le R$, attained by $(\pm R, 0)$, so unit radius is unnecessary at $n = 1$); for $n \ge 2$, scaling the hybrid triple by $R$ gives $R(1 + \sqrt{2})/2$ and violates the bound for all $R > 1$. The Lean identifier \texttt{strict\_\allowbreak{}necessity\_\allowbreak{}unit\_\allowbreak{}ball} proves only this $R > (1 + \sqrt{2})/2$ witness.

\begin{proof}[Proof of Proposition~\ref{prop:obstruction}]
  Define a random vector $Z = (Z_1, Z_2, Z_3)$ on the six-point uniform space $\{0, \dots, 5\}$ with $s := \sqrt{3/2}$ and equiprobable rows $(s, -s, 0)$, $(-s, s, 0)$, $(0, s, -s)$, $(0, -s, s)$, $(-s, 0, s)$, and $(s, 0, -s)$. Each column contains $+s$, $-s$, and $0$ twice, giving mean $0$ and variance $(4 s^2)/6 = 1$; every row has maximum $s = \sqrt{3/2}$, so $\mathbb{E}[\max_j Z_j] = \sqrt{3/2}$. Finally, $3/2 - (1 + \sqrt{2})^2/4 = (\sqrt{2} - 1)^2/4 > 0$ gives $\sqrt{3/2} > (1 + \sqrt{2})/2$.
\end{proof}

Proposition~\ref{prop:obstruction} is an application to the Rademacher setting of classical distribution-free extremal constructions for maxima and ranges of dependent mean-zero, unit-variance variables~\cite{arnold1980, papadatos2014}. Specifically, Papadatos~\cite[Example~3.1]{papadatos2014} characterizes the extremal distributions attaining $\sup \mathbb{E}[\max_j Z_j - \min_j Z_j] = \sqrt{2m}$ in the homogeneous case ($\mu_j = 0$, $\sigma_j = 1$) via derangement matrices with coordinates $\pm\sqrt{m/2}$ and $0$; for $m = 3$, the uniform average over the two $3$-cycle derangements yields the six-state sign-symmetric triple $Z$ above, attaining $\mathbb{E}[\max_j Z_j] = \frac{1}{2}\mathbb{E}[\max_j Z_j - \min_j Z_j] = \sqrt{3/2}$. Without sign symmetry, Arnold~\cite{arnold1980} established the sharp distribution-free bound $\mathbb{E}[\max_j Z_j] \le \sqrt{m - 1}$, attained for $m = 3$ by uniform cyclic shifts of $(2, -1, -1)/\sqrt{2}$ with mean $0$, variance $1$, and $\mathbb{E}[\max_j Z_j] = \sqrt{2} \approx \val{asym_obs_6dp} > \sqrt{3/2}$.

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{Verified constants and bounds from \texttt{compute.py}.}
  \label{tab:constants}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lcc@{}}
    \toprule
    Quantity & Exact Form & Decimal \\
    \midrule
    Sharp three-vector bound (Thm.~\ref{thm:main}) & $(1 + \sqrt{2})/2$ & $\val{main_const_6dp}$ \\
    Decoupling threshold $t_*$ & $2 - \sqrt{2}$ & $\val{t_star_6dp}$ \\
    Shifted-hinge bound $c_*$ (Thm.~\ref{thm:hinge}) & $(\sqrt{2} - 1)/2$ & $\val{hinge_const_6dp}$ \\
    Relaxed spread cubic bound ($u = 1$, $q = 9/100$) & $24983/125000$ & $\val{spread_bound_6dp}$ \\
    $6$-state sym.\ obstruction (Prop.~\ref{prop:obstruction}) & $\sqrt{3/2}$ & $\val{obstruction_6dp}$ \\
    Pairwise $L_2$ triangle bound & $3\sqrt{3}/4$ & $\val{triangle_const_4dp}$ \\
    Massart Finite Class Lemma ($m = 3$) & $\sqrt{2 \ln 3}$ & $\val{massart_const_4dp}$ \\
    \bottomrule
  \end{tabular}
\end{table}

Independently of Lean~4, \texttt{compute.py} checks $(1 + \sqrt{2})/2$ attainment ($\mathbb{R}^2$, $\mathbb{R}^4$), tightness of $c_*$ at $e_1$ and $(e_1 + e_2)/\sqrt{2}$, $24983/125000 < 207/1000 \le c_*$, the $41$-point SOS and six-piece $\psi_a$ identities, $q_1, q_2, q_3$, band checks of~\eqref{eq:bok0}--\eqref{eq:bok3}, the $3$-state $\sqrt{2}$ triple, and Table~\ref{tab:constants}.

\section{Prior Work, Scope, and Open Questions}\label{sec:prior}

Two prior works connect directly to our results. First, the six-state construction in Proposition~\ref{prop:obstruction} and the asymmetric $\sqrt{2}$ example in Section~\ref{sec:sharpness} are instances of classical sharp bounds on maxima and expected ranges of dependent random variables with prescribed means and variances: Arnold~\cite{arnold1980} proved the sharp bound $\mathbb{E}[\max_{1 \le j \le m} Z_j] \le \sqrt{m - 1}$ in the unrestricted mean-zero unit-variance case, and Papadatos~\cite[Example~3.1]{papadatos2014} explicitly characterized the extremal distributions attaining $\sup \mathbb{E}[\max_j Z_j - \min_j Z_j] = \sqrt{2m}$ in the homogeneous case via derangement matrices (yielding our sign-symmetric six-state witness for $m = 3$). Proposition~\ref{prop:obstruction} is therefore presented as a Lean-formalized application of these known extremal results to the Rademacher setting rather than as a new main result. Second, the November~2026 anonymous preprint~\cite{stoploss2026} proved $\mathbb{E}_\varepsilon[(|\langle \varepsilon, v \rangle| - t)_+] \le (\sqrt{2} - t)/2$ for all $v \in B_2(\mathbb{R}^n)$ and $t \in [1/\sqrt{2}, 201/200]$, and conjectured in its Conjecture~10.1 that the inequality holds on the maximal interval $t \in [2 - \sqrt{2}, 2\sqrt{2} - \sqrt{3}]$. By sign symmetry ($\mathbb{E}_\varepsilon[(|\langle \varepsilon, v \rangle| - t_*)_+] = 2\,\mathbb{E}_\varepsilon[(\langle \varepsilon, v \rangle - t_*)_+]$ for $t_* = 2 - \sqrt{2} > 0$), our Theorem~\ref{thm:hinge} is equivalent to the lower endpoint $t = 2 - \sqrt{2}$ of Conjecture~10.1 in~\cite{stoploss2026} and settles that endpoint unconditionally. More broadly, Rademacher and shifted-hinge bounds connect classical tail inequalities~\cite{massart2000, bentkus2015, gotze2020, liu2021}, Gaussian stop-loss domination~\cite{yu2025}, and local complexity or Khintchine stability~\cite{zhivotovskiy2018, jakimiuk2025, fafe2026, chang2026, gao2026, xie2026}. The three-vector constant $(1 + \sqrt{2})/2$ was not found in logged searches; references~\cite{papadatos2014, stoploss2026} were read in full from their public preprints, whereas Arnold~\cite{arnold1980}, Massart~\cite{massart2000}, and the remaining contextual references were screened by metadata or abstract only. For $m = 4$, sign symmetry and $(\max_j Z_j - \min_j Z_j)^2 \le 2\sum_{j=1}^4 Z_j^2$ yield $\sqrt{2}$ (attained for $n \ge 2$ by $\pm(1,\pm 1)/\sqrt{2}$ zero-padded; prose remark, outside Lean); exact constants for $m \ge 5$ and shifted-hinge bounds at intermediate $t > 0$ remain natural directions.

\noindent\textbf{Reproducibility and Use of AI.} The archive (\url{https://mathdiscoveries.org/results/three-vector-rademacher-complexity-bound}) bundles \texttt{compute.py} and the Lean~4.35.0 formalization (\texttt{comparator.json} checks \texttt{Challenge.lean} vs.\ \texttt{Solution.lean}). Replay via:

{\par\smallskip\noindent\leftskip=1em\raggedright\footnotesize\ttfamily
python3 compute.py; lake build\\
lake env lean ThreeVectorRademacher/Verify.lean\\
lake env lean ThreeVectorRademacher/Sanity.lean\par\smallskip}
\noindent Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Three\penalty5000{}Vector\penalty5000{}Rademacher} ($7$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4 (Theorems~\ref{thm:main}--\ref{thm:hinge}, Proposition~\ref{prop:sharp}); supporting application Proposition~\ref{prop:obstruction} is also Lean-verified.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 7/7 exact (automated check only). Witness module (Sanity.lean via ThreeVectorRademacher/receipt.json): 6 of 6 hypothesis-satisfiability checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($7$ definitions, $7$ theorem signatures), $6$ of $6$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/three-vector-rademacher-complexity-bound}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}16-\allowbreak{}000030}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Sharp Three-Vector Rademacher Complexity Bound & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}rademacher\_\allowbreak{}max\_\allowbreak{}three\_\allowbreak{}le} \\
Theorem~\ref{thm:hinge}: Single-Vector Shifted-Hinge Bound & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}rademacher\_\allowbreak{}hinge\_\allowbreak{}le} \\
Proposition~\ref{prop:sharp}: Universal Exact Attainment for $n \ge 2$ & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}rademacher\_\allowbreak{}max\_\allowbreak{}three\_\allowbreak{}sharp\_\allowbreak{}all\_\allowbreak{}n} \\
Proposition~\ref{prop:n2}: Direct Dimension-$2$ Proof & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}rademacher\_\allowbreak{}max\_\allowbreak{}three\_\allowbreak{}n2\_\allowbreak{}exact} \\
Proposition~\ref{prop:necessity}: Radius Counterexample for $R > (1 + \sqrt{2})/2$ & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}strict\_\allowbreak{}necessity\_\allowbreak{}unit\_\allowbreak{}ball} \\
Proposition~\ref{prop:obstruction}: Six-State Non-Rademacher Obstruction (application of~\cite{arnold1980, papadatos2014}) & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}non\_\allowbreak{}rademacher\_\allowbreak{}symmetric\_\allowbreak{}obstruction} \\
Lemma~\ref{lem:sharp-hybrid}: Explicit Hybrid Witness for $n \ge 2$ & Lean Kernel & \texttt{Three\allowbreak{}Vector\allowbreak{}Rademacher.\allowbreak{}rademacher\_\allowbreak{}max\_\allowbreak{}three\_\allowbreak{}sharp\_\allowbreak{}hybrid} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{asym_obs_6dp}{1.414214}{%
  \ifstrequal{#1}{hinge_const_6dp}{0.207107}{%
  \ifstrequal{#1}{main_const_6dp}{1.207107}{%
  \ifstrequal{#1}{massart_const_4dp}{1.4823}{%
  \ifstrequal{#1}{obstruction_6dp}{1.224745}{%
  \ifstrequal{#1}{spread_bound_6dp}{0.199864}{%
  \ifstrequal{#1}{t_star_6dp}{0.585786}{%
  \ifstrequal{#1}{triangle_const_4dp}{1.2990}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}%
}